\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{indentfirst}
\usepackage{lmodern,xcolor,amsmath,amssymb,mathtools,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=172mm,textheight=259mm,headheight=14pt,headsep=12pt,centering]{geometry}
\definecolor{refblue}{RGB}{0,0,255}
\usepackage[unicode,colorlinks,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,linktoc=all,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\newtheoremstyle{paper}{4pt plus 1pt}{4pt plus 1pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\hypersetup{pdftitle={On Han's Conjecture: Algebras with Prescribed Positive Hochschild Homology Dimension},pdfauthor={Qiyue Tang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheoremstyle{upright}{4pt plus 1pt}{4pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{upright}
\newtheorem*{ack}{Acknowledgements}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Perf}{Perf}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathrm{HH}}
\newcommand{\hhd}{\operatorname{hh\mathord{.}dim}}
\newcommand{\gld}{\operatorname{gl\mathord{.}dim}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\RHom}{\mathbf R\!\operatorname{Hom}}
\newcommand{\Lot}{\otimes^{\mathbf L}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\rad}{rad}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.45em,topsep=3pt,itemsep=1pt,parsep=0pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\title[On Han's Conjecture]{On Han's Conjecture: Algebras with Prescribed Positive\\ Hochschild Homology Dimension}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{blue}{tangqy24@mails.tsinghua.edu.cn}}}
\date{December 27, 2026}
\subjclass[2020]{Primary 16E40, Secondary 16E10, 14F08, 16E45}
\keywords{Han's conjecture, Hochschild homology, elliptic curve, dg algebra}
\DeclareMathOperator{\topp}{top}
\newcommand{\Li}{\mathbf L i^*}
\begin{document}\renewcommand{\baselinestretch}{0.91}\normalsize

\begin{abstract}
Han's conjecture asks, in particular, whether the vanishing of
$\HH_i(A)$ for all sufficiently large $i$ implies its vanishing for all
$i>0$. For each integer $n\ge1$ we give a counterexample, a
finite-dimensional complex algebra $A_n$ of Hochschild homology
dimension $n$ with
$\dim_{\C}\HH_n(A_n)=1$.
\end{abstract}
\maketitle
{\small\color{refblue}\tableofcontents}

\section{Introduction}\label{sec:intro}
Let $k$ be a field, $Q$ a finite quiver and $A=kQ/I$, where $I$ is an
admissible ideal. Thus $\mathfrak a^s\subseteq I\subseteq\mathfrak a^2$
for the arrow ideal $\mathfrak a$ and some $s\ge2$. Put
$A^e=A\otimes_k A^{\op}$ and $\HH_i(A)=\Tor^{A^e}_i(A,A)$.
The Hochschild homology dimension of $A$ is
\[
 \hhd A=\inf\{d\in\Z_{\ge0}\mid \HH_i(A)=0\ \text{for all }i>d\},
 \qquad\inf\varnothing=\infty.
\]
Write $\gld A$ for the global dimension of $A$.
In 2004 Han proposed the following conjecture. We quote the published
version \cite[p.~662, \S3.4]{Han}.

\begin{quote}
\textbf{Conjecture 1.} \emph{The following conditions are equivalent:}
\begin{enumerate}
\item $\hhd A<\infty$;
\item $\hhd A=0$;
\item $\gld A<\infty$.
\end{enumerate}
\end{quote}

Condition $(2)$ implies $(1)$. By Keller's result on cyclic homology
\cite[\S2.5]{Keller}, $(3)$ implies $(2)$, as observed by Han
\cite[Proposition~6]{Han}. Indeed, under $(3)$ the inclusion of the
subalgebra spanned by the stationary paths induces an isomorphism on
cyclic homology. The projection onto $A/\rad A$ induces its inverse.
The relative cyclic groups for $\rad A$ vanish, and the Connes exact
sequence gives the vanishing of the relative Hochschild groups. Now
$A/\rad A$ is a product of copies of $k$.

\smallskip\indent\textbf{Earlier results.}
The conjecture arose from a question of Happel \cite{Happel} in 1989.
If $A$ is finite-dimensional over an algebraically closed field and its
Hochschild cohomology groups $\HH^i(A)=\Ext^i_{A^e}(A,A)$ vanish for
all sufficiently large $i$, does $A$ have finite global dimension?
Buchweitz, Green, Madsen and Solberg \cite{BGMS} considered
\[
 A_q=k\langle x,y\rangle/(x^2,xy+qyx,y^2).
\]
For $q\in k^\times$ of infinite multiplicative order they proved that
$\HH^i(A_q)=0$ for $i>2$ and $\gld A_q=\infty$. Han showed that
$\hhd A_q=\infty$ \cite[Proposition~5]{Han}. This calculation suggested
the homological version of the question.

Han deduced the commutative case from work of Avramov and
Vigu\'e-Poirrier and proved the conjecture for monomial algebras
\cite[Theorems~1 and~3]{Han}. For truncated quiver algebras the three
conditions are equivalent to the absence of oriented cycles in the
quiver \cite[Theorem~4]{Han}. In characteristic zero Bergh and Madsen
\cite{BM} proved that a finite-dimensional nonnegatively graded algebra,
with degree-zero part a product of copies of $k$, has infinite Hochschild
homology dimension if its graded Cartan determinant differs from $1$.
In their study of null-square projective algebras, Cibils, Redondo and
Solotar \cite[Remark~2.23]{CRS} singled out the consequence of the
conjecture that vanishing in high degrees implies vanishing in all
positive degrees.

Over any field of characteristic zero, Liu and Shen
\cite[Theorem~1.0.3]{LSdg} constructed a finite-dimensional
differential graded (dg) algebra which is not smooth and whose
total Hochschild homology is finite-dimensional.
For ordinary algebras, Kong, Liu and
Shen \cite[Theorem~1.1]{KLS} constructed a finite-dimensional
$\C$-algebra of infinite global dimension with zero Hochschild homology
in all positive degrees. They used Krah's phantom category on the
blow-up of the plane at ten general points \cite{Krah}. By folding and
partial resolution they realized its one-periodic category as a
singularity category up to dg Morita equivalence.

An earlier preprint of the author \cite[Theorem~1.1]{Tang} gives
such a counterexample over every field. The starting point was an algebra on three vertices with
a nonfull exceptional sequence of Liu and Shen \cite{LSthree}. Separate
choices of relations and modules were used in characteristics $2,3,5$
and $7$. In both constructions $(2)$ holds and $(3)$ fails.
We consider the implication $(1)\Rightarrow(2)$.

The tensor product formula recalled by Han \cite[Lemma~1(3)]{Han} reduces the
construction for all positive dimensions to the case of dimension one.
\begin{theorem}\label{thm:main}
There exists a finite-dimensional basic $\C$-algebra $A$ such that
\[
 \HH_1(A)\simeq\C,\qquad \HH_i(A)=0\quad(i\ge2).
\]
Let $a=\dim_{\C}\HH_0(A)$. For every $n\ge1$ the algebra
$A_n=A^{\otimes_{\C}n}$ satisfies
\[
 \sum_{i\ge0}\dim_{\C}\HH_i(A_n)z^i=(a+z)^n,\qquad
 \hhd A_n=n,\qquad \gld A_n=\infty .
\]
\end{theorem}

Thus $(1)$ fails to imply $(2)$. The construction is defined
over $\Q(p)$, where $p$ is an indeterminate. We pass to $\C$ by sending
$p$ to a transcendental number and extending scalars.

On the blow-up of the plane at nine points of
a smooth cubic we use translation by a point of infinite order twice.
First we construct a bimodule whose derived tensor powers have zero trace
from the second power on. The first trace has classes in degrees zero and one.
A quotient of the tensor square of a cone gives a bimodule with trace
classes in degrees one and four.
Next, gluing two copies of the surface gives a second pair of classes at
the same distance. In a tensor algebra the two pairs give the two
components of the differential in a Koszul complex on two variables. Its homology has
dimension one. Finally a finite diagram lowers the positive Hochschild
degrees by one, and successive extensions give the required ordinary algebra.

\begin{ack}
Qiyue Tang thanks Professor Yang Han for sharing the problem with him
and for informing him of the latest progress on the conjecture.
\end{ack}

\section{Traces of bimodules}\label{sec:pre}

An ordinary algebra is split basic if its quotient by the Jacobson radical
is a product of copies of the field. We use cochain complexes.
Write $H_i=H^{-i}$, $M[s]^j=M^{j+s}$ with differential $(-1)^s d_M$,
$\topp M=\sup\{j:H^jM\ne0\}$ and $D_k=\Hom_k(-,k)$.
Here $\sup\varnothing=-\infty$ and $|x|$ denotes cochain degree.
A complex is connective if $\topp M\le0$. We use the Koszul sign
$(-1)^{|x||y|}$ for interchange, including in opposite algebras.
A bimodule map of degree $d$ satisfies $f(axb)=(-1)^{d|a|}af(x)b$.
The left action on $M[s]$ has the factor $(-1)^{s|a|}$.
Write $(u,v)=\RHom(u,v)$ and $\Hom^j(u,v)=H^j(u,v)$.
The fibre of a map is its cone shifted by $[-1]$.

For a dg algebra $B$, $\Perf(B)$ consists of the left modules obtained
from $B$ by finite sums, shifts, cones and summands in the derived category.
For generators $b_i$ take $B=\End(\bigoplus b_i)^{\op}$ in a dg model.
Then $Be_i$ represents $b_i$ and $e_iBe_j=(b_i,b_j)$.
A dg functor $F$ has kernel $(b_i,Fb_j)$ in these entries.
Juxtaposition denotes derived tensor product over the intervening algebra,
in the order of composition, unless chain models are specified.
Unsubscripted tensors are over the field.
For a bimodule $M$ put
\[
 \Tr_B(M)=B\Lot_{B^e}M,\qquad \HH(B)=\Tr_B(B),\qquad
 \HH_i(B)=H_i\HH(B).
\]
We recall the chain arguments used below. A semi-free resolution, or resolution by cells, is
obtained by mapping shifted free generators to cycles spanning cohomology
and successively adjoining generators to kill the kernel on cohomology.
For a cycle mapping to $dy$ the new generator maps to $y$.
One may use vertex projectives throughout. Maps from such a resolution
to an acyclic complex are null homotopic by extending the homotopy one
generator at a time. Also, tensoring with an acyclic module is acyclic
by the cell filtration and exactness of filtered unions. We call these
properties homotopical projectivity and flatness, respectively.
A homotopically projective module is homotopy equivalent to its cell
resolution since the cone is acyclic and homotopically projective.

For a homotopically projective bimodule the trace is the quotient by
the span of $bm-(-1)^{|b||m|}mb$, by the balancing relations for the
diagonal. There are natural isomorphisms
\begin{equation}\label{eq:rotation}
 \Tr_B({}_BU_C\,{}_CV_B)\simeq\Tr_C(VU),\qquad
 \Tr_{B\otimes C}(M\boxtimes N)\simeq\Tr_B(M)\otimes\Tr_C(N),
\end{equation}
where $\boxtimes$ denotes exterior product. Indeed, balanced products
of bimodule cell resolutions are homotopically projective over the outer
rings. On pairs of cells the middle coefficient is a complex of vector
spaces, a sum of shifts of the field and contractible pairs.
The first formula now interchanges $U,V$ in the quotient by both
balancing relations. The second follows by taking exterior resolutions.
In particular, for $v$ perfect and $v^\vee=(v,B)$,
$\Tr_B(u\boxtimes v^\vee)=(v,u)$.

Adjoining perfect objects or changing generators preserves these formulas
and their maps. The two bimodules of morphisms between the old and new
objects compose to the diagonals by evaluation. This holds on generators
by Yoneda and extends in each argument to cones, shifts and summands.
Insert the diagonals and apply \eqref{eq:rotation}. This also proves
invariance under dg functors inducing quasi-isomorphisms on the
generating morphism complexes.
The flip of the two factors in $B^e$ gives $\HH(B^{\op})\simeq\HH(B)$.
For the general conventions see \cite{Kdg}.

A dg algebra is smooth if its diagonal is perfect and proper if its
total cohomology is finite dimensional. Over a smooth algebra any module
with finite total cohomology is perfect, by tensoring a finite construction
of the diagonal with that module. This applies to $B^e$ as well by
exterior product. For smooth proper $B$, $u,v\in\Perf(B)$ and a bimodule $M$,
the Serre kernel $S_B=D_kB$ satisfies
\begin{equation}\label{eq:serre}
 (v,S_Bu)\simeq D_k(u,v),\qquad (M,S_B)_{B^e}\simeq D_k\Tr_B(M).
\end{equation}
The first identity follows on free modules by evaluation and then on
perfect modules. The second is tensor-Hom adjunction.

A collection is full if it generates the perfect category. We use finite cones
with their usual matrix model. On a sum of shifts add a strictly
triangular map $q$ of degree one to the differential, with $dq+q^2=0$
in the endomorphism complex. Between two such objects the differential
on $f$ becomes $df+q'f-(-1)^{|f|}fq$.

In a triangular gluing the morphisms between blocks go in only one
direction. The normalized bar resolution relative to the object fields
computes the trace since insertion of units contracts the augmentation
and the product of fields is separable. Cyclic strings stay in one block,
so Hochschild homology is additive. The same holds for kernels of
functors preserving each block. In a finite directed category with only
scalars at each vertex and finite morphism complexes, strict strings
have bounded length. The resolution thus proves smoothness and only
vertex classes contribute to Hochschild homology. For an exceptional
sequence (scalar endomorphism cohomology and acyclic backward morphisms)
one can retain the forward complexes and diagonal scalars alone.
The inclusion is a quasi-isomorphism on each morphism complex.
Gluing two smooth proper blocks along a perfect bimodule $W$ preserves
smoothness. Indeed, with $B$ the product of the blocks, the algebra
$J=B\oplus W$ has $W\Lot_B W=0$ by the direction of the arrows.
Its diagonal is the cone of $J\Lot_B W\Lot_B J\to J\Lot_B J$
given by the difference of multiplications. Expansion by the number of $W$ factors leaves the
identity for zero and the augmented interval for one.
Both terms are induced from perfect bimodules.

\begin{lemma}\label{lem:tensor}
Let $T=T_D(Q)$ be a tensor algebra with the tensor differential.
Suppose the positive ordinary tensor powers of $Q$ are homotopically projective
bimodules. In length zero its Hochschild complex is $\HH(D)$ and
in length $r>0$ it is
$\Cone(1-\rho:\Tr_D(Q^r)\to\Tr_D(Q^r))$,
where $\rho$ rotates one factor with the graded sign.
\end{lemma}
\begin{proof}
Use the exact sequence
\[
 0\longrightarrow T\otimes_D Q\otimes_D T
 \xrightarrow{a\otimes q\otimes b\,\mapsto\,aq\otimes b-a\otimes qb}
 T\otimes_D T\xrightarrow{\rm mult}T\longrightarrow0 .
\]
In length $r$ it is the augmented interval with $r$ edges tensored with
$Q^r$. The first term is induced from $Q$. Resolve the middle one
by inserting a cell resolution $\Delta_D\to D$ of the diagonal,
using flatness up to homotopy on both sides. The first term is homotopically projective, so its two maps lift up to
homotopy to this resolution. On traces in length $r>0$
the comparison to the ordinary quotient is
$Q^r\otimes_{D^e}\Delta_D\to Q^r\otimes_{D^e}D$, a quasi-isomorphism.
Thus one can compute both faces in that quotient.
Under $[a\otimes b]\mapsto(-1)^{|a||b|}[ba]$ they give
$(-1)^{(|a|+|q|)|b|}[baq]$ and $(-1)^{|a|(|q|+|b|)}[qba]$.
The first face on the quotient has inverse $[u q]\mapsto[u\otimes q\otimes1]$
for the last factor $q$. In length one the two faces agree.
In length zero only the resolved middle term contributes.
\end{proof}

\section{Two morphisms of kernels}\label{sec:geo}

We construct over $\Q$ a directed algebra $R$ and morphisms
$XY\xrightarrow{f}Z\xleftarrow{g}YX$ inducing isomorphisms on traces.
We need zero trace for each positive power of $\Cone(f)$ and each mixed
word in $YX,Z$.

\subsection*{The surface}
On the smooth projective cubic $E:y^2=x^3-2$ with origin $O$ at
infinity take $P=(3,5)$. It has infinite order. At the good primes
$5,7$ there are $6,7$ points respectively. Cubing permutes $\mathbb F_5$,
and over $\mathbb F_7$ just the three cube roots of $-1$ give affine
points, two each. At a good prime $q$ a point of prime order $\ell\ne q$
retains its order since multiplication by $\ell$ in the formal parameter
at $O$ has unit linear term and hence trivial kernel on the reduction
kernel. The counts exclude every prime order.

Blow up $\PP^2$ at $z_j=jP$, $1\le j\le9$, obtaining $S$ with exceptional
curves $B_j$, line class $H$ and strict transform $i:E\hookrightarrow S$.
Put $\mathcal L_a=\OO_E([aP]-[O])$. The normal bundle and translation are
\[
 \nu=\OO_E(3H-\textstyle\sum_j z_j)=\mathcal L_{-45},
 \qquad \tau(x)=x+13P .
\]
Indeed $H|_E\sim3[O]$, and divisor classes of degree zero add by the
group law. Translation preserves each such class. A nontrivial line bundle
of degree zero is acyclic, and a line bundle of degree $a>0$ has
$h^0=a$, $h^1=0$ by Riemann--Roch and $\omega_E=\OO_E$.
For the dual the dimensions are interchanged.

Write $q_0=i^*q$ for a line bundle $q$. Set
\[
 b=\OO_S,\quad d=\OO_S(-B_1),\quad c=\OO_S(H-B_2-B_3),\quad e=c(-B_1).
\]
The line through $2P,3P$ meets $E$ again at $-5P$. Its section of $c$
is invertible on $B_1$. Thus $c_0=\OO_E([-5P])$, $e_0=\mathcal L_{-6}$,
and multiplying by this section and that of $B_1$ gives
$x_0:d\to c$ restricting to $x_E$ with zeros $P,-5P$.

We use the full strong exceptional sequence
\begin{equation}\label{eq:list}
 (Q_i)=(\OO_S(-2H),\OO_S(-H),\OO_S(-B_1),\ldots,\OO_S(-B_9),b).
\end{equation}
Here strong means that all morphism cohomology is in degree zero.
Cohomology of pullbacks from the plane is unchanged. Locally the
blow-up of the affine plane is the total space of $\OO_{\PP^1}(-1)$,
whose functions come from $\bigoplus_{r\ge0}\OO_{\PP^1}(r)$,
giving the polynomial ring and no higher cohomology. Apply the
projection formula. In a divisor difference a positive $B_j$ can
be removed using the acyclic quotient $\OO_{B_j}(-1)$.
A negative $B_j$ imposes evaluation at $z_j$ by the divisor sequence. Thus backward
differences reduce to $-H,-2H$ or $-B_j$, all acyclic, and forward
ones impose at most one independent condition on constants, lines
or conics. Also $(Q_i,e)$ has cohomology only in degree zero.
It tests forms of degrees $1,2,3$ at subsets of the three noncollinear
points $z_1,z_2,z_3$, which impose independent conditions already on
lines. In particular $(b,e)=0$, since the only linear form through
all three points is zero.

For fullness work first over an algebraic closure. The pullback of
the Koszul complex of two lines cutting out a point gives the point
sheaf off the centres. At $z_j$ the image in $b$ is $\OO_S(-B_j)$
and the kernel of $\OO_S(-H)^2\to b$ is $\OO_S(-2H+B_j)$
by determinants. Thus its cohomology sheaves are $\OO_{B_j}$ and
$\OO_{B_j}(-1)$ in degrees $0,-1$. The first is a quotient of $b$
by a term of \eqref{eq:list}, hence truncation gives the second.
Their point sequences give all remaining point sheaves. An object
right orthogonal to the list therefore vanishes after scalar extension,
since the dual Koszul complex at a point tests its derived fibre up to
a shift and a line. Nakayama's lemma and faithful flatness give the
assertion over $\Q$. Indeed successive cones of evaluations from the
$Q_i$, in reverse order, leave an object of this right orthogonal.

Put $R_0=\End(\bigoplus Q_i)^{\op}$. Mapping its vertex projectives
to $Q_i$ identifies $\Perf(R_0)$ with $\mathcal S=\Perf(S)$ by the
morphism calculation and fullness. On $S^2$ the external products
$Q_i\boxtimes Q_j^\vee$ with the second order reversed give the
same conclusion by K\"unneth and the point test. Here sheaf duals
are taken into the structure sheaf. A kernel $K$ acts by tensoring
with the pullback of the input from the second variable and pushing
forward to the first, deriving all operations. Its trace is
$\Tr_S(K)=\RG(S,\mathbf L\Delta_S^* K)$ for the diagonal $\Delta_S$.
Indeed on an external generator both sides are $(Q_j,Q_i)$.
Composition contracts the middle factors by the same formula.
Higher cohomology of the contracted pairs vanishes, so the comparisons
commute with matrices and total differentials on the bounded projective
models provided by the product collection.

\subsection*{Three additional objects}
Put $\mathcal U=\mathcal L_{34}$,
$u=i_*(\mathcal U\nu)$, $v=i_*\mathcal U[2]$ and $\pi=\OO_{B_1}$.
Adjoin orthogonal points $T_0,P_0$ before $\mathcal S$ and a point
$A_0$ after it. Each point has scalar endomorphisms. For the inclusion
$J$ the cross terms are
\[
\begin{gathered}
 (T_0,Jq)=(u,q),\quad (P_0,Jq)=(\pi,q),\quad
 (Jq,A_0)=(q,v),\\
 (P_0,A_0)=(\pi,v),\qquad (T_0,A_0)=\Q .
\end{gathered}
\]
Use composition on bounded projective complexes, followed for the last
pair by a functional $(u,v)\to\Q$ nonzero on $H^0$. Indeed the Cartier
equation gives $\Li i_*L$ with factors $L,L\nu^{-1}[1]$ for a line
bundle $L$ on $E$. Hence $\Hom^0(u,v)=\Ext_E^1(\mathcal U,\mathcal U)=\Q$
by adjunction and the cohomological dimension of the curve. Extend
the functional from cycles by a splitting. It is applied only at the
final pair, so composition stays associative. Start on $q=Q_i$ and take
the perfect closure. The left and right adjoints $\ell,r$ of $J$
exist by perfectness of the two restricted modules over $R_0$.

The sequences $0\to d\to b\to\pi\to0$ and $0\to e\to c\to\pi\to0$
are related by the section of $c$, trivialized on $B_1$. Their boundaries
give triangles
\[
 Jd\longrightarrow D\longrightarrow P_0\longrightarrow Jd[1],
 \qquad Je\longrightarrow C\longrightarrow P_0\longrightarrow Je[1].
\]
Testing against the old objects gives
\[
\begin{array}{c|cccc}
 &T_0&A_0&D&C\\ \hline
 \ell&u&0&b&c\\
 r&0&v&d&e
\end{array}
\]
since $\ell P_0=\pi$, $rP_0=0$ and $\ell$ recovers the boundaries.
The section gives a map of triangles $h:D\to C$ inducing $1_{P_0}$.
It spans $(D,C)\simeq(D,P_0)=\Q$ since $(D,Je)=(b,e)=0$.
The composite $Jd\to D\to C\to Jc$ with the adjunction unit is $Jx_0$,
as the unit restricts to $Je\to Jc$. Furthermore
$(D,A_0)=(b,v)=0$ by the composition rule for $P_0$, and
$(T_0,C)=(u,e)=0$ by $(T_0,P_0)=0$ and the degree-zero calculation on $E$.

The ordered generators
\[
 T_0,\quad (JQ_i[2])_{Q_i\ne b},\quad D[2],\quad Jb[2],\quad A_0
\]
form a full strong exceptional sequence. They recover $P_0$ from $D,Jd$.
For $D$ the two tests against $Jq$ give $(b,q),(q,d)$, and
$(D,D)=\Q$ since $(b,d)=0$. For the ends, Cartier duality gives
$u^\vee=i_*\mathcal U^{-1}[-1]$ by dualizing a local divisor resolution,
and
\[
 (u,q[2])=\RG(E,\mathcal U^{-1}q_0)[1],\qquad
 (q[2],v)=\RG(E,q_0^{-1}\mathcal U).
\]
The degrees of the restrictions in \eqref{eq:list} are $-6,-3,-1,0$.
In the last case both tests vanish and in the other cases they are
concentrated in degree zero. Applying $(T_0,-)$ to the triangle for $D$ gives
$(T_0,D[2])\simeq(u,d[2])$ since $(T_0,P_0)=0$.

Take $R$ to be the opposite of the degree-zero endomorphism algebra of
these generators. Truncating the dg algebra at zero, retaining cycles
there, and projecting to cohomology gives the required equivalence.
Thus $R$ is directed on fifteen vertices. Also $C_*=C[2]$ is an ordinary
module by the tests $(Q_i,e),(D,C),(T_0,C),(A_0,C)$.
Write $D_*=D[2]$, $E_*=D_*^\vee$, $F_*=T_0^\vee$, now using module duals.
Then $F_*A_0=E_*C_*=\Q$ and $E_*A_0=F_*C_*=0$. Set
\[
 X=A_0\boxtimes E_*,\quad Y=C_*\boxtimes F_*,\quad
 U=XY=A_0\boxtimes F_*,\qquad V=YX=C_*\boxtimes E_* .
\]
Both $U$ and $V$ have trace $\Q$.

\subsection*{The translation}
Write $\Gamma=\{(x,\tau x)\}\subset E^2$, $\Delta=\Delta_E$,
$j=i\times i$. With $\mathcal M=\mathcal L_{-13}$ we have
$\OO(\Gamma-\Delta)=\mathcal M\boxtimes\mathcal M^{-1}$.
On the generic fibre over the second coordinate the difference
$[y-13P]-[y]$ represents $\mathcal M$. Removing its pullback and a
principal divisor leaves only fibres. Restriction to $\{O\}\times E$
gives the other factor. Set
\[
 Z_E=(\mathcal U\boxtimes\mathcal U^{-1})(\Gamma),\quad
 Z_S=j_* Z_E[1],\qquad F=i_*\tau^*\Li .
\]
The graph has trivial normal bundle and $\tau^*\mathcal U\simeq\mathcal U$.
The divisor sequence gives the triangle of kernels
\[
 U_S=v\boxtimes u^\vee\xrightarrow{f_S}Z_S
        \longrightarrow j_*\OO_\Gamma[1]\longrightarrow U_S[1].
\]
The third term acts by $F[1]$ since projection to the first coordinate
identifies the graph with $E$ and the second projection is $\tau$. In each internal product the kernel
of $\Li i_*$ has just the two cohomology sheaves $\OO_\Delta$ and
$\Delta_*\nu^{-1}$ in degrees $0,-1$ by the Cartier equation.
Truncating at the $m-1$ junctions shows that $F^m$ has factors
$j_*(\OO_{\Gamma_{\tau^m}}\otimes\mathrm{pr}_1^*\nu^{-a})[a]$,
$0\le a<m$, with multiplicities. All graphs miss the diagonal
since $13mP\ne O$ for $m>0$. Hence $\Tr_S(F^m)=0$.

Write $\widehat K=JKr$. This preserves products and traces by $rJ=1$
and rotation. The identity maps of $v,u$ give $Jv\to A_0$, $T_0\to Ju$
and hence $a:\widehat U_S\to U$. Put
\[
 Z=\Cone\big(\widehat U_S\xrightarrow{(\widehat f_S,-a)}
                    \widehat Z_S\oplus U\big),\qquad f:U\to Z .
\]
Here $f$ is inclusion of the second summand followed by the cone map.
Its cone $G=\widehat F[1]$ satisfies, for $m\ge1$,
\begin{equation}\label{geo:open}
 \Tr_R(G^m)=0,\qquad E_*G^m A_0=F_*G^m C_*=E_*G^m C_*=0 .
\end{equation}
Indeed the last three tests on $S$ are from $b[2]$ to $F^mv[m]$,
from $u$ to $F^m e[2+m]$, and from $b[2]$ to $F^m e[2+m]$.
Their factors are shifts of the cohomology of $\mathcal L_l$ with
$l=34+45a,-40+45a,-6+45a$, respectively, $a\ge0$.
Here the two layers of $\Li u$ give indices $-40+45a$ and
$5+45a=-40+45(a+1)$ in the second test. All indices are nonzero. Moreover $(a',Gb')=(\Li\ell a',\tau^*\Li r b')[1]$
on the fifteen generators. The nonzero sources have bundle factors
shifted by $[0],[1]$ or $[2]$, the targets by at least $[2]$.
The upper bound on cohomology is $1+2-2-1=0$. Thus $G$ and $Z$ are
connective, and $f$ induces an isomorphism on traces.

\subsection*{The other morphism}
Put $\mathcal B=Z_E\otimes(c_0^{-1}\boxtimes d_0)$.
By adjunction $\Hom^0(c\boxtimes d^\vee,Z_S)=H^1(E^2,\mathcal B)$.
Now $\mathcal B|_\Delta=c_0^{-1}d_0$ as the graph misses $\Delta$, and
\[
 \mathcal B(-\Delta)=(\mathcal U\mathcal M c_0^{-1})
      \boxtimes((\mathcal U\mathcal M)^{-1}d_0).
\]
Both factors have degree $-1$, so only $H^2$ survives, of dimension one.
In the exact sequence
\[
 0\to H^1(\mathcal B)\xrightarrow{\rm res}H^1(c_0^{-1}d_0)
       \xrightarrow{\delta}H^2(\mathcal B(-\Delta))
\]
the dual of $\delta$ is restriction to $\Delta$, by dualizing the
divisor sequence into the canonical bundle and using adjunction.
With invariant differentials it is multiplication of sections of
$c_0(\mathcal U\mathcal M)^{-1}$ and $\mathcal U\mathcal M d_0^{-1}$.
Their unique zeros are $-26P,22P$ since $\mathcal U\mathcal M=\mathcal L_{21}$.
Their product is nonzero and independent of $x_E$. The middle space has
dimension two. Thus $H^1(\mathcal B)$ is a line and any generator $\alpha$
satisfies $x_E\,\mathrm{res}(\alpha)\ne0$ in $H^1(\OO_E)$.

Let $g_S:c\boxtimes d^\vee\to Z_S$ represent $\alpha$.
Its trace takes $x_0$ to a nonzero class. Indeed after the natural map
$\mathbf L\Delta_S^* j_*Z_E[1]\to i_*\mathbf L\Delta_E^*Z_E[1]$
this class is the product just computed. The adjoint of the natural
map is the pullback of the counit $\mathbf L j^*j_* Z_E[1]\to Z_E[1]$,
so precomposition gives precisely the restriction of $\alpha$.
Define
\[
 g:V\simeq C\boxtimes D^\vee\longrightarrow Jc\boxtimes(Jd)^\vee
               \xrightarrow{\widehat g_S}\widehat Z_S\longrightarrow Z .
\]
The shift of $C_*$ cancels the dual shift in $E_*$.
The first arrow uses $C\to Jc$, $Jd\to D$, and sends $h$ to $x_0$
on traces. Since $\Tr_S(f_S)$ is invertible, the resulting class comes
from a nonzero element of $\Hom^0(u,v)$. On this line $\Tr_R(a)$ is
the chosen nonzero functional. The equality $\Tr_R(f)\Tr_R(a)=
\Tr_R(\widehat Z_S\to Z)\Tr_R(\widehat f_S)$ proves that $\Tr_R(g)$
is invertible.

Finally filter $Z$ by $U\to Z\to G$. Then
\begin{equation}\label{geo:cuts}
 E_*Z^r A_0=F_*Z^r C_*=0\quad(r\ge0),\qquad E_*Z^r C_*=0\quad(r>0).
\end{equation}
For pure $G$ use \eqref{geo:open} and the basic pairings. Otherwise
cut at the first or last $U=A_0\boxtimes F_*$ to obtain $E_*G^a A_0$
or $F_*G^a C_*$ with $a\ge0$. Cutting at all occurrences of
$V=C_*\boxtimes E_*$ in a mixed cyclic word in $V,Z$ now gives a factor
$E_*Z^r C_*$ with $r>0$, so its trace vanishes.

\section{The traces of all powers}\label{sec:powers}

Let $I,J_1$ be rational vector spaces with bases $i_1,i_2$ and
$j_1,j_2$, respectively. Set $K=I\otimes J_1$, $\mathcal Y=Y\otimes J_1$
and $B=R\ltimes\mathcal Y$, the square-zero extension.
Its radical is $\rad R\oplus\mathcal Y$. Indeed, this ideal has
semisimple quotient $\Q^{15}$. If $(\rad R)^l=0$, every product of
$2l$ factors in the ideal vanishes, since it contains either two
$\mathcal Y$ factors or $l$ consecutive radical factors from $R$.

Replace $C_*$ in $Y$ by a finite projective resolution. This gives
a quasi-isomorphism $\widetilde B\to B$ of square-zero extensions.
Write $Y,\mathcal Y,V$ also for the resulting projective models.
Choose a bounded finite bimodule projective model for $Z$ and represent
$f,g$ by chain maps, using the augmentation and $E_*C_*\simeq\Q$
to identify $XY$ with $U$. Rescale $g$ over $\Q$ so that on traces
it agrees with $f$ after rotation of $XY$ to $YX$. This is possible
since both trace maps are isomorphisms of one-dimensional spaces.

As $F_*C_*=0$ in the derived category, $\mathcal Y\otimes_R\mathcal Y$
is acyclic. The diagonal of $\widetilde B$ is represented by the cone of
\[
 \widetilde B\otimes_R\mathcal Y\otimes_R\widetilde B
 \longrightarrow\widetilde B\otimes_R\widetilde B,\qquad
 b\otimes y\otimes b'\longmapsto by\otimes b'-b\otimes yb'.
\]
In fact the multiplication augmentation is the identity in the part
with no $\mathcal Y$. With one $\mathcal Y$ the augmented sequence
has maps $(1,-1)$ and summation. All terms with at least two are acyclic.
Both terms of the cone are induced from perfect $R$-bimodules since
$\widetilde B$ is bounded projective on either side over $R$.
This proves smoothness. Taking traces gives
\[
 \HH(\widetilde B)\simeq
 \Cone\big(\Tr_R(\mathcal Y\otimes_R\widetilde B)\to
                  \Tr_R(\widetilde B)\big)\simeq\HH(R)\simeq\Q^{15}
\]
by $\Tr_R(Y)=F_*C_*=0$ and directedness. These results pass to $B$.

\subsection*{The bimodule}
Extend scalars to $k=\Q(p)$ with $p$ indeterminate, retaining the
notation for the extended objects. Put
\[
 \beta=p\,i_1\otimes j_1+(1-p)i_2\otimes j_2,\qquad
 P_\beta:J_1\otimes I\to K,\qquad P_\beta(j_a\otimes i_b)=\delta_{ab}\beta .
\]
On $M=(X\otimes I)\oplus(Z\otimes K)$ let $\mathcal Y$ act on
the first summand on the right by $f\otimes1_K$ and on the left by
$g\otimes P_\beta$. Both actions land in the second summand and
vanish there. Thus $M$ is a dg $\widetilde B$-bimodule. It has no
positive cohomology and is perfect by smoothness and finite total
cohomology. Derived extension along $\widetilde B\to B$ on both sides
preserves its underlying cohomology, tensor powers up to equivalence
and their traces. We compute in the dg model.

For $m\ge1$ insert the diagonal cone at every junction of the
$m$ cyclically numbered factors, including the last junction. This
gives the complex for $\Tr_B(M^m)$ with terms
\begin{equation}\label{geo:circle}
 \bigoplus_{y_1,\ldots,y_m\in\{0,1\}}
 \Tr_R(M_1L_{y_1}\cdots M_mL_{y_m}),\qquad
 L_0=R,\quad L_1=\mathcal Y[1].
\end{equation}
In addition to the internal differential $d_0$, each edge $y_i=1$
gives the signed difference of two faces, the right action $f_i$
on vertex $i$ and the left action $g_i$ on vertex $i+1$.
The indices are taken modulo $m$, with each position labelled.

Indeed, first take semi-free bimodule resolutions of the $M_i$.
Inserting the cones preserves the derived trace. For free cells
$\widetilde B\otimes W_i\otimes\widetilde B$ in all positions,
balancing and then taking the cyclic quotient leaves the $W_i$
tensored over $k$ with the respective junction complexes. The
comparison is therefore the tensor of the identity maps of $W_i$
and the diagonal augmentations. Pass to the cell filtrations and
filtered unions.
Cancelling the outer $\widetilde B$ factors leaves ordinary tensors
and trace over $R$. The resolutions restrict to homotopically
projective $R$-bimodules by one-sided projectivity of $\widetilde B$
over $R$. As $M$ itself is bounded projective over $R^e$, the
augmentations are homotopy equivalences over $R^e$. Filtering by
edge count therefore permits replacement by $M$ in
\eqref{geo:circle}. The comparison respects the faces and is natural
in the factors by using bar resolutions.

\subsection*{The two possible contributions}
Write $x_i=1$ for $X$ and $x_i=0$ for $Z$ at vertex $i$.
Retain the summands with $x_i=y_i$ for every $i$. All others are
$d_0$-acyclic. Indeed, cut a cyclic word at each outer product $X,Y$.
By \eqref{geo:cuts}, a segment $XZ^aX$ or $YZ^aY$ gives zero for
$a\ge0$, and $XZ^aY$ gives zero for $a>0$. Thus each $X$ must be
immediately followed by $Y$ and conversely each $Y$ preceded by $X$.

Let $\iota,\pi$ be inclusion and projection for the retained terms.
On each discarded summand omit the coefficient spaces, split off the cycles over $\Q$ and invert
$d_0$ from the chosen complement onto the boundaries. Extend this
homotopy $h$ by the identity on coefficient spaces and by zero on
retained terms. Then $d_0h+hd_0=1-\iota\pi$ and $h^2=h\iota=\pi h=0$.
Write $\delta$ for the face differential. Set
\[
 j=(1+h\delta)^{-1}\iota,\qquad d'=d_0+\pi\delta j .
\]
The series terminates since each face deletes an edge.
Using $j=\iota-h\delta j$ and $(d_0+\delta)^2=0$ gives
$(1+h\delta)(d_0+\delta)j=\iota d'$. Hence $j$ intertwines the
differentials and $(d')^2=0$ since $\pi j=1$. For the edge filtration
the associated graded map of $j$ is the quasi-isomorphism $\iota$.

In any term of $\pi\delta j$ let $a_i,b_i$ count the uses of
$f_i,g_i$. Each edge is used at most once. The final indices satisfy
\[
 y'_i=y_i-a_i-b_i,\qquad x'_i=x_i-a_i-b_{i-1}.
\]
Equality at both ends implies $b_i=b_{i-1}$ for all $i$. If all
$b_i=0$, only a single $f_i$ contributes, since its image is retained
and killed by $h$. Otherwise each $g_i$ occurs once, taking the word
$(XY)^m$ to $Z^m$.

With only $f_i$ faces and coefficients omitted we get
$E_m=\Tr_R(\Cone(f)^m)$, since each pair of consecutive slots
$M_iL_{y_i}$ gives the cone $[XY\to Z]$ with $X$ in degree zero.
Thus $E_m$ is acyclic by \eqref{geo:open}. With coefficients restored,
each term using all $g_i$ contracts $j_{s_i}$ against $i_{r_{i+1}}$
and inserts $\beta$ at every vertex. Consequently the differential on
$E_m\otimes K^{\otimes m}$ is
\[
 d_f\otimes1+D_m\otimes(\beta^{\otimes m}\lambda_m),\qquad
 \lambda_m\Big(\bigotimes_{i=1}^m(i_{r_i}\otimes j_{s_i})\Big)
   =\prod_{i=1}^m\delta_{s_i,r_{i+1}},\qquad r_{m+1}=r_1 ,
\]
where $d_f$ is the differential of $E_m$ and $D_m$ is rational,
including all signs, since $h$ acts trivially on the coefficients.
The subcomplex $E_m\otimes\ker\lambda_m$ is
acyclic. Since $\lambda_m((i_1\otimes j_1)^{\otimes m})=1$, the
quotient identifies via $\lambda_m$ with $E_m$ carrying differential
$d_f+\sigma_mD_m$, where
$\sigma_m=\lambda_m(\beta^{\otimes m})=p^m+(1-p)^m$.

For $m>1$ the derivative of this polynomial at zero is $-m$,
so $\sigma_m$ is transcendental over $\Q$. A nonzero maximal-rank
minor in each degree of $d_f$ (the empty minor for rank zero) gives a minor of $d_f+zD_m$ with
nonzero constant term. It stays nonzero at $\sigma_m$. Thus no rank
decreases. Two consecutive ranks sum to at most the intervening
dimension since the differential squares to zero. Equality holds
for $d_f$, hence also for the quotient, proving acyclicity.

\subsection*{The connecting map}
For $m=1$ the retained terms form a subcomplex, as both faces
take $XY$ to $Z$. Its inclusion is a quasi-isomorphism by the edge
filtration. Taking internal homology gives $1-\beta\lambda_1:K\to K$
from homological degree one to zero by our normalization. The kernel
and cokernel are generated by $\beta$ and its class since
$\lambda_1(\beta)=1$.

Over $k[\varepsilon]/(\varepsilon^2)$ multiply the left action of
$\mathcal Y$ by $1+\varepsilon$. The resulting bimodule gives
$0\to M\xrightarrow{\varepsilon} M_\varepsilon\to M\to0$ over $k$,
split over $R^e$. The retained subcomplex is natural for these maps.
For the middle term the map on internal homology becomes
$1-(1+\varepsilon)\beta\lambda_1$, with kernel $k\varepsilon\beta$.
This kernel is its degree-one trace homology, since the two unshifted
traces are concentrated in degree zero. Reduction kills the kernel.
The exact sequence of traces therefore makes the connecting map
injective from degree one to degree zero, hence bijective.
Transporting the triangle to $B$ gives the following result.

\begin{proposition}\label{prop:foundation}
The ordinary split basic $\Q$-algebras $R,B$ are smooth with
$\HH(R)\simeq\HH(B)\simeq\Q^{15}$ in degree zero. The perfect
$R$-bimodules $V,Z$ have no positive cohomology. The map
$\Tr_R(g):\Tr_R(V)\to\Tr_R(Z)$ is an isomorphism between copies
of $\Q$ in degree zero, and every word containing both $V$ and $Z$
has zero trace. Over $k=\Q(p)$ the perfect $B$-bimodule $M$ has
no positive cohomology and satisfies
\[
 \Tr_B(M)\simeq k\oplus k[1],\qquad \Tr_B(M^m)=0\quad(m\ge2).
\]
The connecting map $\partial:M\to M[1]$ induces an isomorphism
$H_1\Tr_B(M)\to H_0\Tr_B(M)$.
\end{proposition}

\section{Separating the two trace classes}\label{sec:gap}

We first construct a map out of $M$ which detects just the class of
degree zero. We use a finite diagram to make the trace of the target
one-dimensional.

\begin{lemma}\label{lem:poset}
For a smooth finite-dimensional ordinary $\Q$-algebra $B$ there is a
finite poset $\mathsf P$ with a least element and a diagram $L$ of finite free
left $B$-modules on $\mathsf P$ such that, for $G(i)=\Hom_B(L(i),B)$, evaluation
$\varepsilon:L\Lot_{\Q[\mathsf P]}G\to B$ has a section in the derived category
of bimodules. Here $e_i\Q[\mathsf P]e_j$ has basis the arrow $i\to j$ if $i\le j$
and is zero otherwise. Arrows multiply from left to right.
\end{lemma}

\begin{proof}
Use first the free rational linearization $\mathcal D$ of the category of
modules $B^r$, $r\ge0$, and all $B$-linear maps. Each actual map $f$
gives a basis vector $[f]$. Extend $L(X)=X$ and $G(X)=\Hom_B(X,B)$
linearly on these arrows. We claim that $L\Lot_{\mathcal D}G\to B$
is a quasi-isomorphism. It suffices to check underlying rational complexes.

Let $C_i(X)$, $i\ge0$, be the normalized reduced group chains of $(X,+)$
in degree $i+1$ over $\Q$. Thus we take the free space on $X^{i+1}$
modulo tuples containing a zero. The boundary in positive
degrees is the alternating sum of the two end deletions and the inner
faces adding adjacent entries, ordered from left to right. The map
$[x]\mapsto x$ augments $C$ to $L$. Each $C_i$ is projective as a functor,
since the tuples give a basis of $\mathcal D(B^{i+1},-)$ by evaluation on
the free basis. If $e_j$ sets coordinate $j$ to zero, the natural
idempotent $\prod_j(1-e_j)$ has kernel spanned by degenerate tuples.
Its image realizes the normalized quotient. Naturally $H_i(C)(X)=\bigwedge^{i+1}_{\Q}X$.
Indeed the additive group is a filtered union of finitely generated free
abelian groups. For $\Z^r$ the Koszul resolution on $t_j-1$ over the
Laurent polynomial ring gives the exterior algebra on rationalized
degree-one homology, with basis the cross products of the cyclic
generators. This description is natural since degree one generates.
Passing to the union gives the formula and the augmentation identifies
$H_0(C)$ with $L$.

The central family $[2\,1_X]-2[1_X]$ acts invertibly on the homology
of $\Cone(C\to L)$, by the scalars $2^{i+1}-2$ from $i>0$.
On a bounded below homological projective replacement of this cone
the same family thus acts by a quasi-isomorphism. After tensoring over
$\mathcal D$ with $G$ it still acts by a quasi-isomorphism, since
an acyclic bounded below complex of projectives is contractible.
By balancing it acts by zero on this tensor product. Hence
$C\otimes_{\mathcal D}G$ computes $L\Lot_{\mathcal D}G$.
By Yoneda the terms before normalization
become $G(B)^{i+1}$, with degeneracies
inserting zeros. Indeed each such insertion
comes from precomposing the representing maps with a coordinate
projection. Their images span the whole space for $i>0$, leaving only
$G(B)$ in degree zero. Evaluation there sends $\varphi$ to $\varphi(1)$,
proving the claim.

The two-sided bar realizing the claim has in degree $n$ one copy of
$X_0\otimes_\Q G(X_n)$ for each string $X_0\to\cdots\to X_n$ of actual
maps. Faces compose or act on the endpoints.
This bar computes the derived product by resolving $L$ by sums of
representables, with identity insertion contracting the augmented
resolution objectwise. Lift a finite projective
$B^e$-resolution of $B$ to this bar over the identity, using surjectivity
onto cycles at each step. The images of its finite generators use finitely
many strings. Retain these and all their faces, including strings with
identity arrows, as a finite semisimplicial set. One can find such a
lift by enumerating finite face-closed lists of rational matrices and
solving the linear chain map and augmentation equations.

Subdivide twice, distinguishing different face embeddings. Label each
face by its last vertex and each inclusion by the intervening composite. On a simplex sum the flags
$\{\pi_0\}\subset\{\pi_0,\pi_1\}\subset\cdots\subset\{0,\ldots,n\}$
over permutations $\pi$ with their signs. Transport the first coefficient
from $0$ to $\pi_0$ and keep the last. This preserves augmentation and
commutes with the boundary. Omitting a nonfinal face cancels in pairs
by interchanging the two successive additions, with equal transports by
functoriality. Omitting the full face gives the boundary sign $(-1)^i$
times the remaining permutation sign for $i=\pi_n$, acting on the first
coefficient for $i=0$ and on the dual coefficient for $i=n$.
After one subdivision the vertices of each simplex have distinct face
dimensions, so each subface inclusion is unique. The second subdivision
is the nerve of the face poset. The two subdivision maps therefore send
the lift into the normalized bar of this finite diagram. Adjoin a least
element with value zero, which contributes zero on every new chain.
The resulting lift gives the section.
\end{proof}

Apply Lemma~\ref{lem:poset} to the rational $B$ of
Proposition~\ref{prop:foundation}, then extend scalars to $k=\Q(p)$.
The bar and the section commute with this exact extension.
Write $C_0=k[\mathsf P]$ and $j:B\to LG$ for the section. The functor
$L:\Perf(C_0)\to\Perf(B)$ has right adjoint $G$ by finite freeness.

Glue $C_0,B$ with inclusions $Y,I$ and cross morphisms
$(Yc,Ib)=\Hom_B(Lc,b)$ on vertex projectives, with the natural actions
and reverse morphisms zero. The resulting triangular algebra $J$ is
smooth since the finite cross bimodule over smooth blocks is perfect.
It is split basic since the cross ideal squares to zero, and
$\HH(J)=k^{|\mathsf P|+15}$ by triangularity. Denote adjoints by superscripts
$L,R$. They exist by dualizing the inclusion bimodules over the
smooth proper blocks. Testing on projectives gives
$I^LY=L$, $Y^RI=G$, $I^RY=0$ and $I^RI=I^LI=1_B$.

Put $M'=IMI^R$ and $T'=S_JYY^R$, where $S_J=D_kJ$.
Rotation gives $\Tr_J((M')^r)=\Tr_B(M^r)$ for $r\ge1$.
The entries of $M'$ test $Mb$ against projectives or free modules
$Lc$, or vanish. Also $(a,T'b)=D_k(Y^Rb,Y^Ra)$ on projectives,
and both arguments are ordinary modules. Thus both kernels are connective.
Serre duality gives $Y^RS_JY=S_{C_0}$, so
\[
 \Tr_J(T')\simeq\Tr_{C_0}(S_{C_0})
 \simeq D_k\RHom_{C_0^e}(C_0,C_0)\simeq k .
\]
Indeed dualizing the diagonal bar gives the middle identification.
Normalized cochains relative to the vertices have one scalar per strict
chain, given by its endpoint arrow, with alternating face differential.
The least element contracts the nerve.

Choose $\alpha:M\to S_B$ corresponding to a nonzero functional on
$H_0\Tr_B(M)$.
For the block idempotent $e$ of $B$ we have $I=Je$, $I^R=eJ$.
As a right $B$-module $Je$ is projective by freeness of the $L(c)$.
Thus $I^L=\Hom_{B^{\op}}(Je,B)$ and
$S_BI^L=D_k(Je)=eD_kJ=I^RS_J$ as bimodules. Hence
\[
 M\xrightarrow{\alpha} S_B\xrightarrow{S_B j} S_BLG\simeq I^RT'I
\]
corresponds by adjunction to $a:M'\to T'$. For the counit map
$q:T'\to S_J$ one has $I^RqI=S_B\varepsilon$, since
$I^LYY^RI\to I^LI\simeq1_B$ pairs $L(c)$ with its dual on each
vertex, by multiplication of the inclusion bimodules. Thus $qa$ corresponds to
$S_B(\varepsilon j)\alpha=\alpha$. By naturality of
$\Hom^0_{J^e}(-,S_J)=D_kH_0\Tr_J(-)$, the map $H_0\Tr_J(a)$ is nonzero.

\begin{proposition}\label{prop:gap}
The finite-dimensional ordinary algebra $H=(J\otimes R)^{\otimes2}$
is smooth and split basic. There is a bounded complex $N$ of
finite projective bimodules in degrees $\le-1$ with
\[
 \HH(H)\simeq k^{[15(15+|\mathsf P|)]^2},\qquad
 \Tr_H(N)\simeq k[1]\oplus k[4],\qquad \Tr_H(N^r)=0\quad(r\ge2).
\]
A closed degree-three operator $s$ on $N$ satisfies $s^2=0$ and induces
an isomorphism $H_4\Tr_H(N)\to H_1\Tr_H(N)$.
\end{proposition}
\begin{proof}
The exterior product formula gives $\HH(H)$. Tensoring diagonal resolutions
proves smoothness, and the sum of the radical ideals in the factors is
nilpotent with quotient a product of copies of $k$. Put
\[
 A=M'\boxtimes V,\quad D=T'\boxtimes Z,\quad
 f=a\boxtimes g:A\to D,\quad b=(I\partial I^R)\boxtimes1_V:A\to A[1].
\]
The trace of $f$ maps $k\oplus k[1]$ to $k$ isomorphically in degree
zero, and $b$ induces an isomorphism from degree one to degree zero
on trace homology. Every word in $A,D$ of length
at least two containing $A$ has zero trace by the $M'$ factor for
pure powers and by $V,Z$ for mixed words.

Take bounded finite projective bimodule models of $A,D$, splitting off
surjective top differentials in positive degrees, and represent $f,b$
by chain maps. Put $N=\Cone(f)^{\boxtimes2}/D^{\boxtimes2}$.
Every term contains $A[1]$, giving the asserted bound. In $N^r$ filter
by the number of occurrences of $A[1]$. For $r\ge2$ each graded summand
has a coordinate containing $A$, hence zero trace. Since $\Tr(\Cone(f))=k[2]$,
the quotient gives the triangle $k\to k[4]\to\Tr_H(N)\to k[1]$ with
zero first arrow.

Project onto the quotient $A[1]\boxtimes A[1]$. On the first factor
apply the shifted operator $b$ of degree one, and on the second use
$A[1]\xrightarrow{b[1]} A[2]\xrightarrow{f[2]} D[2]$, viewed as a
degree-two map to $D$. Include the result in the subcomplex
$A[1]\boxtimes D$. This defines $s$, of degree $1+2=3$, with square
zero since projection kills that subcomplex. The differential from
$A[1]\boxtimes D$ to $D\boxtimes D$ disappears in the quotient, so
inclusion is a chain map. On traces projection is
an isomorphism in degree four by the cone projections in degree two.
The two factors then give the shifted degree-zero classes. The boundary
to $k[1]$ applies $f$ in the first factor up to sign, giving a nonzero
class as required.
\end{proof}

\section{Translation on two copies of the surface}\label{sec:glue}

Over $k=\Q(p)$ return to $F=i_*\tau^*\Li$ of Section~\ref{sec:geo}.
We construct a functor with zero trace on all positive powers and
compute two operations on its morphism spaces. In this section and
the next, $X$ denotes a cone in a new category.

\subsection*{The gluing}
Put $Y=\OO_S$ and $Z=FY=i_*\OO_E$. Let $q:Y\to Z$ be restriction. Write $\epsilon:FZ\to Z$ for the map induced by the
counit $\Li i_*\OO_E\to\OO_E$. Thus $\epsilon Fq=1_Z$ by adjunction.
We arrange this identity on complexes. Work on bounded finite projective
$R_0$-complexes and represent $F$ by tensoring with a bounded finite
projective bimodule complex. Since $Y=R_0 e$ for a vertex $e$, add to
the kernel a contractible pair $R_0\otimes R_0$ in degrees $-1,0$ with
identity differential. In degree zero give $q$ the extra component
$y\mapsto y\otimes e$. On the new summand $R_0\otimes R_0e$ take
$x\otimes w\mapsto\lambda(w)xe$, where $\lambda:R_0e\to k$ is linear
with $\lambda(e)=1$, and take zero elsewhere. This splits $q$ on graded
modules, so $Fq$ is also graded split injective. For any representative $\epsilon_0$ we have
$\epsilon_0Fq-1=dh$ in the Hom complex. Extend $h$ along $Fq$ to a
graded map $h'$ and use $\epsilon=\epsilon_0-dh'$.

Take copies $a,b$ of this category, with
\[
 (A_a,B_b)=(A,Z)\otimes(Y,B),\qquad (B_b,A_a)=0 .
\]
Use the two outer compositions. On $h\otimes g$, precomposition by $u$
has sign $(-1)^{|g||u|}$ and postcomposition by $v$ has sign
$(-1)^{|h||v|}$. Extend $F$ acting on each block by
\[
             F(h\otimes g)=\epsilon F(h)\otimes F(g)q .
\]
This respects both actions and differentials since $\epsilon,q$ are
closed of degree zero. Extend to finite cones by matrices.
The generators $Q_{i,a},Q_{i,b}[1]$ in that order have no positive
morphism cohomology. Indeed $\topp(Q_i,Z)\le1$ by restriction to the
curve and $\topp(Y,Q_i)\le0$ by \eqref{eq:list}. The shift subtracts
one from the cross bound. Retain forward complexes and diagonal scalars,
then truncate at zero with cycles in degree zero. Let $C$ be the graded
opposite of the resulting endomorphism algebra. Thus $C$ is finite,
directed, nonpositive and $\HH(C)=k^{24}$. The above functor gives a
perfect kernel over $C$ by Section~\ref{sec:pre}. Each power preserves
both blocks, so
\begin{equation}\label{eq:Ftrace}
 \Tr_C(F^r)\simeq\Tr_S(F^r)^{\oplus2}=0\qquad(r\ge1).
\end{equation}

Put $X=\Cone(Y_a\xrightarrow{q\otimes1}Y_b)$ and $t=FX$.
The three bounds needed below are
\begin{equation}\label{eq:bounds}
       \topp F\le1,\qquad \topp X^\vee\le1,\qquad \topp t\le2 .
\end{equation}
For $F$ the diagonal blocks test two bundles on the curve. Cross
entries have bound $1+1-1=1$ from $(Q_i,Z)\otimes(Y,FQ_j)[1]$.
For $X^\vee$ the tests on the first block are $(Y,Q_i)[-1]$.
On the second they are the fibres of
$(Y,Q_j)[1]\to(Y,Z)\otimes(Y,Q_j)[1]$, with the two bounds $-1,0$.
Finally $t$ is the cone of $Z_a\to Z_b$. Testing from $Q_{i,a}$ gives
the cone of $(Q_i,Z)\to(Q_i,Z)\otimes(Y,Z)$, and testing from
$Q_{i,b}[1]$ gives $(Q_i,Z)[-1]$. Both have upper bound two.

\subsection*{Two classes}
Put $q_1=q$, $p_1=1_Z$ and, for $r\ge1$, define
$q_{r+1}=F(q_r)q$ and $p_{r+1}=\epsilon F(p_r)$. Then $p_r q_r=q$, $p_{r+1}F(q_r)=1_Z$ by
induction, and $F^r X$ is the cone of $p_r\otimes q_r$ for $r\ge1$.
Composition with $p_r$ gives a quasi-isomorphism
\[
                  (Y,F^rY)\longrightarrow (Y,Z)=\RG(E,\OO_E).
\]
Indeed $\Cone(\epsilon)=i_*\tau^*\nu^{-1}[2]$ by the Cartier calculation.
Its successive images under $F$ have factors $i_*\nu^{-j}$ up to shift
with $j>0$. All are acyclic on taking sections, since $\nu$ has infinite
order. Factoring $p_r$ as a product of the $F^j(\epsilon)$ proves the
assertion. On $W=H^*(Y,Z)=k1\oplus k\eta$ with $|\eta|=1$, the map
$h\mapsto\epsilon F(h)q$ induces $\tau^*$ by adjunction, hence the
identity by duality with invariant differentials. Here $1$ denotes $[q]$.

The complex $(X,F^rX)$ is the homotopy fibre of
\[
 (Y,F^rY)^{\oplus2}\longrightarrow (Y,Z)\otimes(Y,F^rY),\qquad
 (c,c')\longmapsto p_r c\otimes q_r-q\otimes c' .
\]
Indeed, write $X=Y_a[1]\oplus Y_b$ with its cone differential.
In degree $n$ take diagonal entries $(-1)^nc,c'$ and cross entry
$(-1)^n u$, where $u$ has unshifted degree $n-1$. The reverse entry
vanishes. In the $u$ coordinate the matrix differential gives
$-du-(p_rc\otimes q_r-q\otimes c')$, as in the shifted cone. On cohomology the map
is $(c,c')\mapsto c\otimes1-1\otimes c'$ on $W^{\oplus2}$.
The kernel is the scalar diagonal and the cokernel is spanned by
$\eta\otimes\eta$. A homogeneous basis consists of
\[
       \beta_r\in\Hom^0(X,F^rX),\qquad
       \gamma_r\in\Hom^3(X,F^rX),
\]
represented by the diagonal pair $(q_r,q_r)$ and by the cross entry
corresponding to $\eta\otimes\eta$ shifted by $[-1]$. Write
$\beta=\beta_1$, $\gamma=\gamma_1$. Composition gives
\begin{equation}\label{eq:arrows}
 F(\beta_r)\beta=\beta_{r+1},\quad F(\gamma_r)\beta=\gamma_{r+1},
 \quad F(\beta_r)\gamma=\gamma_{r+1},\quad F(\gamma_r)\gamma=0 .
\end{equation}
For the second equality the two entries of a cross representative
$h\otimes g$ become $\epsilon F(h)q$ and
$p_{r+1}F(g)q=\epsilon F(p_r g)q$ after identification by $p_{r+1}$.
These represent the original classes. For the third, postcomposition on
the second entry gives $p_{r+1}F(q_r)=1$. The first follows from the
recursion, and two cross entries compose to zero.

\section{A tensor algebra and its Hochschild homology}\label{sec:tensor}

We use $F,X,t$ of Section~\ref{sec:glue} and actual tensor products
on the models specified below.
A finite cell module is a graded sum of finitely many shifted vertex
projectives with a filtration by these cells preserved by the differential.

\subsection*{Choice of complexes}
For $C$, $C^{\op}$ and $C^e$, modules with finite total cohomology have
finite cell models with generator degrees at most their cohomological
upper bound. Indeed in each case there is a directed order, reversing
the opposite factor and using a product order for $C^e$. Evaluation
from vertex projectives tensored with representatives of a cohomology
basis kills the value at the last vertex. Taking cones in reverse order
kills all values without changing previous zeros. Reading the triangles
backwards gives a finite cell model, since maps out of cell modules can
be represented by chain maps. In such a model any scalar pivot in the
differential modulo the off-diagonal ideal can be cancelled.
Choose a generator $a$ with such a pivot and replace the corresponding
generator by $da$. This is a graded basis change by invertibility
modulo the nilpotent ideal. Divide out the contractible pair $a,da$.
The quotient is again a cell model since a differential only uses
generators of strictly higher degree over a nonpositive algebra.
When all pivots have been removed, a highest generator is closed and
survives modulo the ideal with zero differential, so it is not a boundary.

By \eqref{eq:bounds} choose a bimodule model $U$ of $F$, a right
module model $V$ of $X^\vee$ and a left module model $L$ of $t[3]$,
with terms in degrees at most $1,1,-1$, respectively. Here $U^m$
denotes the $m$-fold balanced tensor over $C$ and $U^0=C$.
Products of bimodule cells are finite sums of outer projectives on
the graded level, by taking a homogeneous basis in the middle corner.

\subsection*{Two letters}
Let $D_0$ be the graded tensor algebra over $C$ on
\[
                  U[2]x\ \oplus\ U[2]y\ \oplus\ U^2[5]w .
\]
The symbols distinguish copies. In addition to the internal
differentials use the cone differential from the third summand to
the difference of the two words $xy-yx$ in $U^2[4]$, using the
identity on the underlying ordered factors in both words.
Extend by the Leibniz rule. The square vanishes by the cone sign.
Give $x,y,w$ weights $1,1,2$ and $C$ weight zero. Write $D_{0,m}$
for the part of weight $m$. Its degrees are at most $-m$.
There is a multiplicative comparison
\begin{equation}\label{eq:normal}
 D_{0,m}\longrightarrow U^m[2m]\otimes k[x,y]_m
\end{equation}
killing $w$ and retaining the ordered $U$-factors with the commutative
monomial of the letters. Here $k[x,y]_m$ is in degree zero.

This is a quasi-isomorphism. Expand $w$ as $xy$ and filter increasingly
by the number of pairs $x$ before $y$. On the associated graded only
the $xy$ face remains. In any expanded word the adjacent occurrences
$xy$ are disjoint. Each subset of them can be replaced by $w$.
At each such position the resulting complex has a factor equal to
the cone of the identity of $U^2[4]$, contractible as a bimodule.
Only $y^i x^{m-i}$ remain. These map isomorphically to the right side
of \eqref{eq:normal}, and the filtration in each weight is finite.

Also $\HH(D_0)\simeq\HH(C)$. In each weight filter the Hochschild
chains increasingly by the total number of $w$'s, bounded by half the
weight. The associated graded has just the internal differentials on
the generators and the Hochschild boundary. With $j$ occurrences of
$w$ in weight $m$ the tensor length is $m-j$. Both faces in
Lemma~\ref{lem:tensor} preserve these counts. In positive weight each
word is a shift of $U^m$, with zero trace by \eqref{eq:Ftrace}.
The weight-zero chains are those of $C$.

\subsection*{The differential on a right module}
Take $H,N,s$ from Proposition~\ref{prop:gap}. Set
\[
 E=H\otimes C,\qquad D=H\otimes D_0,\qquad
 K=N\boxtimes(L\otimes V),\qquad P=K\otimes_E D .
\]
Thus $\HH(D)\simeq\HH(E)$ by \eqref{eq:rotation}. The terms of $K$
are in degrees at most $-1$. We modify the tensor differential of $P$
by maps raising weight. For this purpose use the complexes
\[
 \Theta_m=\underline{\Hom}_{C^{\op}}(V,V\otimes_C D_{0,m}),\qquad
 \mathcal A_m=(k\oplus k\varepsilon)\otimes\Theta_m,\quad
 |\varepsilon|=3,\quad \varepsilon^2=d\varepsilon=0 .
\]
Here $\underline{\Hom}$ denotes the complex of graded maps with differential
the graded commutator with $d$. Extend the maps on $V$ by right
$D_0$-linearity. Composition then adds weights. The graded tensor product
acts on $P=N\boxtimes(L\otimes V\otimes_C D_0)$ with $\varepsilon$
acting by $s$ on $N$ and the identity on the $L$ factor understood.
These are graded left $E$-linear and right $D$-linear operators.

By \eqref{eq:normal} and evaluation for perfect $X$,
\begin{equation}\label{eq:theta}
 H^j\Theta_m=\Hom^{j+2m}(X,F^mX)\otimes k[x,y]_m .
\end{equation}
Indeed the derived Hom from $X^\vee$ to $X^\vee U^m$ is
$X^\vee U^m X=(X,F^m X)$. Under this identification the class of
$\alpha:X\to F^i X$ acts on $z:X\to v$ by
$\psi_\alpha(z)=(-1)^{|\alpha||z|}F^i(z)\alpha$.
Indeed, the map on $V$ tensored with $X$ takes $1_X$ to $\alpha$.
Moving it past $1\otimes z$ gives the stated sign. For another such class $\lambda$
this gives
\[
 \psi_\alpha\psi_\lambda
       =(-1)^{|\alpha||\lambda|}\psi_{F^i(\lambda)\alpha}
\]
with monomials multiplied, since the shifts by $2i$ are even.

Take closed representatives $a,b$ of $\psi_\beta x,\psi_\gamma y$
in $\Theta_1$, of degrees $-2,1$. Start with
$\delta_1=\varepsilon\otimes a+1\otimes b$. Its square represents
\[
                   1\otimes b^2+\varepsilon\otimes(ab-ba)
\]
in cohomology. The first term vanishes by $\Hom^6(X,F^2X)=0$,
the second by \eqref{eq:arrows}. Choose $\delta_2\in\mathcal A_2^1$
with $d\delta_2=-\delta_1^2$. Inductively, if
$\nabla=d_P+\sum_{i<m}\delta_i$ squares to zero below weight increase
$m$, its square in increase $m$ is closed by
$\nabla\nabla^2=\nabla^2\nabla$. This identity holds already in the
formal operator algebra with its Hom differential. For $m\ge3$,
$H^2\mathcal A_m$ vanishes by \eqref{eq:theta}, as both degrees
$2+2m,2m-1$ exceed three. Take $\delta_m$ of degree one with
differential the negative of that obstruction. Let $l$ be the smallest degree of a homogeneous cell generator
of $V$. A component of degree one sends a generator of degree $j$
to degree $j+1$ in the target, whose top term, including the
$\varepsilon$ factor, has degree at most $3+1-m$. Therefore
$\mathcal A_m^1=0$ for $m>3-l$. At these weights exactness of the
obstruction forces it to be zero. Thus the recursion gives a finite differential
$d_P+\sum_{m>0}\delta_m$ on $P$.

\subsection*{The trace calculation}
Use this differential and put $Q=D\otimes_E P$, $T=T_D(Q)$.
We call a factor $K$ a mark. The underlying graded algebra is free
over $E$ on $K$ and the three generating summands of $D_0$ tensored
with $H$. Its differential preserves mark count and never decreases
the weight in the other letters.

For $r\ge1$ write $P_r=P^{\otimes_E r}$, with right $D$-action on
the last factor. Then $Q^{\otimes_D r}=D\otimes_E P_r$.
The bimodules $P_r$ over $E^e$ and $D\otimes_E P_r$ over $D^e$
are homotopically projective.
Indeed each mark is a graded sum of shifted outer vertex projectives,
since $N$ has projective bimodule terms and $L,V$ are cell models.
An unmarked letter has graded cells $H\boxtimes(Ce\otimes fC)$,
projective on each side separately. In a word containing a mark,
cutting there leaves a graded projective on either side, by tensoring
outwards from the two outer factors of the mark. More explicitly, each
additional letter preserves sums of shifted vertex projectives on
the adjacent side, using a homogeneous basis of the intervening
corner of $C$ and the regular $H$-action. For $D\otimes_E P_r$
induce the two outside projectives to $D$ on the left and right.
For instance, on the graded level $P_r$ is a sum of terms
$K D^{(m_1)}\cdots K D^{(m_r)}$ with $D^{(i)}=H\otimes D_{0,i}$ here
denoting a weight component. For the $D$-bimodule take $D$ on both
ends and such components only in the $r-1$ intervening places.
All generators have degrees bounded above, and the differential
uses only strictly higher generators. Adjoining them in decreasing
degree proves the assertions, also on the associated graded for weight.

Taking graded commutator quotients gives
\begin{equation}\label{eq:mark}
 \Tr_D(Q^{\otimes_D r})\simeq
 (D\otimes_E P_r)/[D,D\otimes_E P_r]\simeq P_r/[E,P_r].
\end{equation}
The last map sends $[d\otimes v]$ to $(-1)^{|d||v|}[vd]$.
Balancing follows by moving elements of $E$ around the last quotient,
and $[v]\mapsto[1\otimes v]$ is inverse. The right module rule makes
these chain maps.

Filter by weight at least $m$. The weight-$m$ part has degrees at
most $-m-r$, so the filtration is finite in each degree. On the
associated graded the corrections disappear. Use \eqref{eq:normal}
in the derived trace at each mark. For $r\ge2$ every term has factor
$\Tr_H(N^r)=0$. For $r=1$ the first page is
\[
             (k[1]\oplus k[4])\otimes(k[3]\oplus k)
                      \otimes k[x,y],\qquad |x|=|y|=-2 .
\]
Indeed in weight $m$ the second factor comes from
$V U^m L=(X,F^{m+1}X)[3]$ by rotating $L$ and evaluating.
The shift $[2m]$ in \eqref{eq:normal} is now included in the degrees
of the monomials. The first differential is induced by $\delta_1$. In the rotated product
$V U^m L$ the map on $V$ inserts the new factor immediately before $U^m$.
Thus the formula for $\psi_\alpha$ applies with $v=F^{m+1}X[3]$,
giving $F(z)\alpha$ up to the displayed Koszul sign.
On the first pair it takes the degree-four homology class to the
degree-one class times $x$, by $s$ and the action of $\beta$ in
\eqref{eq:arrows}. On the second it takes the shifted $\beta_{m+1}$
to the shifted $\gamma_{m+2}$ times $y$. Choose the low basis vector of $\Tr_H(N)$ to be the image of
the high one under $s$. The displayed operations then have coefficients
$\pm1$ and anticommute by the graded tensor rule. In particular the
odd operator for $y$ picks up $(-1)^{|n|}$ on crossing $n\in\Tr_H(N)$,
so the two $y$ arrows have opposite signs. If $e_{ij}$
uses the high class in the first pair for $i=1$ and in the second for
$j=1$ and the low classes otherwise, the homological degree of
$e_{ij}x^a y^b$ is $1+3(i+j)+2(a+b)$. Rescaling the four basis
vectors gives
\[
 d_1 e_{00}=0,\quad d_1 e_{10}=x e_{00},\quad
 d_1 e_{01}=y e_{00},\quad d_1 e_{11}=x e_{01}-y e_{10}.
\]
Indeed the monomials have even degrees, the two lower arrows fix
the scales of $e_{10},e_{01}$, and $d_1^2=0$ fixes the relative sign
at $e_{11}$. This is the Koszul complex. Filtering by the exponent of $x$ first pairs
each $\beta$ with the $\gamma$ having one more $y$. The survivors
are the $\gamma$ classes at $x^i$. The remaining map pairs the high
class at $x^i$ with the low one at $x^{i+1}$. Both filtrations are
finite degree by degree, and the sole survivor at $1$ in homological
degree one admits no further differential. Consequently
$\Tr_D(Q)\simeq k[1]$. Lemma~\ref{lem:tensor} adds the cone of zero
on this trace to $\HH(D)$, proving the following.

\begin{proposition}\label{prop:free}
The algebra $E=H\otimes C$ is finite dimensional and nonpositive,
with $\HH(E)$ concentrated in degree zero. The graded tensor algebra
$T$ over $E$ has finitely many generators of strictly negative degrees
of the two types $Ee\otimes fE$ and $H\boxtimes(Ce\otimes fC)$
up to shifts, where $e,f$ are vertex idempotents in the respective
algebras. Their differentials have no constant
term, and $\HH(T)\simeq\HH(E)\oplus k[1]\oplus k[2]$.
\end{proposition}

\section{From a tensor algebra to an ordinary algebra}\label{sec:window}

\subsection*{A finite diagram}
Take $E,T$ as in Proposition~\ref{prop:free}. Give $E$ weight zero and
each bimodule generator of degree $-d$ weight $d$, independently of
the previous filtration. Since $E$ is nonpositive, the differential of
this generator has weight at most $d-1$. Write $T_{\le h}$ for the
subcomplex of weight at most $h$, zero for $h<0$. Let $m$ be the
largest generator weight. Form the dg category
\[
 \mathcal L(i,j)=T_{\le j-i}\qquad(0\le i,j\le m)
\]
with composition given by multiplication. Its total dimension is
finite since at most $m$ generators occur in a word. For $i\le j$ denote
the copy of $1$ by $h_{ij}$. Here $e_j\mathcal L e_i=\mathcal L(i,j)$, with multiplication
in the order of composition and covariant left modules. The functor $\mathcal L\to T$ forgetting
the indices gives extension and restriction bimodules $U,V$, respectively.
They have a copy of $T$ at each index with actions by multiplication,
$U$ on the left over $T$ and $V$ on the right over $T$.

\begin{lemma}\label{lem:layers}
The counit $UV\to T$ is a quasi-isomorphism. If all
$M(h_{0i}):M_0\to M_i$ are quasi-isomorphisms for a left
$\mathcal L$-module $M$, so is the unit $M\to VUM$.
\end{lemma}
\begin{proof}
Resolve $U$ on the right by the normalized bar resolution relative to
$S=\prod_{i=0}^m E$. Its terms in length $l$, before the shift $[l]$, are
$U\otimes_S(\mathcal L/S)^{\otimes_S l}\otimes_S\mathcal L$.
The internal differential in length $l$ has sign $(-1)^l$,
and bar faces enter with alternating signs. The middle indices strictly
increase, so $l\le m$.
Unit insertion contracts the augmented resolution over $S$.
For homotopical flatness, filter $T$ and $\mathcal L(i,j)$ by increasing
weight. Each graded piece is a sum of balanced products of shifted
bimodules $Ee\otimes fE$ or $H\boxtimes(Ce\otimes fC)$, with vertex
idempotents in $E$ or $C$, respectively. The empty product is $E$.
Each factor is homotopically flat on both sides. For example, as
a left module the second type is the projective
$E(1_H\otimes e)$ tensored over $k$ with $fC$. Tensoring with it
preserves acyclicity, and the right module argument uses $Ce$.
The same holds for products
by successive tensoring with an acyclic test module, and for the
filtration by graded splitting and exactness of unions. Induction
from $S$ preserves right homotopical flatness by restriction of the
test module, so the bar length filtration proves it for the resolution.

Tensor with $V$ and filter by total weight. In the associated graded,
fix a word with generator weights $d_1,\ldots,d_n$ in the order of
action. Only the coefficient differentials and bar faces remain.
A cut records the number $p$ of letters already applied and the
current index $i$. These cuts form the poset
\[
 \mathcal I=\{(p,i)\mid 0\le p\le n,\ 0\le i\le m\},\qquad
 (p,i)\le(r,j)\ \Longleftrightarrow\
 p\le r,\quad j-i\ge\sum_{p<a\le r}d_a .
\]
In length $l$ we have a strict chain of $l+1$ cuts. Indeed the end
segments are unrestricted, and the displayed inequality is precisely
the condition on each intermediate segment. Balancing over $E$
identifies all coefficient complexes with that of the uncut word.
The faces delete cuts by the identity on coefficients. Thus multiplication
is the augmentation of the nerve chains tensored with this complex.
Reversing the numbering of the faces amounts to multiplying in
length $l$ by $(-1)^{l(l+1)/2}$.

Every nonempty interval of consecutive columns $p$ has contractible
nerve. Collapse the last column $r$ to $(r,m)$. If another column
remains, the strict lower set of this point now has greatest element
$(r-1,m-d_r)$. Indeed $d_r\le m$ and every lower cut $(p,i)$
satisfies $m-d_r-i\ge\sum_{p<a<r}d_a$. Send the point
to this element. The two order maps are respectively above and below
the identity and hence homotopic to it on nerves by the corresponding
natural transformations. Iteration leaves one chain. This proves the
counit assertion on graded pieces, hence on successive stages and
their union.

For the unit, take a semi-free replacement of $M$, preserving the
hypothesis. Tensor the resolution with $M$ and count weight outside
$M$. In the associated graded any nonempty segment acting on $M$
gives zero. The remaining diagram of $E$-modules can be replaced
by the constant diagram $M_0$ via $M(h_{0i})$, by the flatness above
and the finite length filtration. The first cut has $p=0$, and its
deletion gives zero if the next cut has $p>0$. Thus we obtain chains
of the nerve relative to the columns $p>0$, with the word complex
tensored over $E$ with $M_0$. For $n>0$ both nerves are nonempty and
contractible. For $n=0$ the single column gives $M_0$. To test the unit objectwise, at index $i$
lift it to $x\mapsto[1_i\mid x]$ in length zero since the
augmentation to $U\otimes_{\mathcal L}M$ is a quasi-isomorphism for
semi-free $M$. After precomposition by $M(h_{0i})$ this is inclusion
at the vertex $(0,i)$ of the constant diagram. It gives an isomorphism
on homology, as all positive weight quotients are acyclic.
\end{proof}

\subsection*{The cones}
Take $P_i=\mathcal L(i,-)$ and put
\[
 Z_i=\Cone(P_i\xrightarrow{h_{0i}^*}P_0),\qquad
 Z=\bigoplus_{i=1}^m Z_i,\qquad R_*=\End_{\mathcal L}(Z)^{\op}.
\]
With $Z^\vee=\RHom_{\mathcal L}(Z,\mathcal L)$, Yoneda on the two
terms gives $Z^\vee M\simeq\RHom_{\mathcal L}(Z,M)$ and
$Z^\vee Z\simeq R_*$, the latter as $R_*$-bimodules.
Here $z\cdot f^{\op}=(-1)^{|z||f|}f(z)$, and $\phi\otimes z$
corresponds to the opposite of $x\mapsto(-1)^{|z||x|}\phi(x)z$.
Let $J$ be the cone of evaluation $ZZ^\vee\to\mathcal L$,
$z\otimes\phi\mapsto(-1)^{|z||\phi|}\phi(z)$, using the map from
the derived to the ordinary balanced product. To multiply on the left by
$Z^\vee$, take a bimodule cell resolution $W\to Z^\vee$ over
$R_*\otimes\mathcal L^{\op}$. As a right $\mathcal L$-module $Z^\vee$ is a shifted cone of finite
projectives. The resulting map is
\[
 (Z^\vee\otimes_{\mathcal L}Z)\otimes_{R_*}W
 \simeq R_*\otimes_{R_*}W\simeq W\longrightarrow Z^\vee
\]
by the rank-one formula above. Indeed if $w\in W$ has image $\omega$,
both contractions of $\phi\otimes z\otimes w$ evaluated at $x$ give
$(-1)^{|z||\omega|+(|z|+|\omega|)|x|}\phi(x)\omega(z)$.
Thus $Z^\vee J=0$. Each column of $J$ satisfies the unit hypothesis
since applying $\RHom_{\mathcal L}(-,M)$ to the defining triangle of
$Z_i$ tests $M(h_{0i})$. Also $UZ=0$ since the arrows become identities.
Thus $U\simeq UJ$ and Lemma~\ref{lem:layers} gives $J\simeq VUJ\simeq VU$.
Here the unit for $J$ is a bimodule map in the derived category.
On a bimodule cell resolution the formula $x\mapsto1_i\otimes x$
respects the right action and the unit test applies to each column.
Taking traces and rotating the products gives a triangle
\[
 \HH(R_*)\longrightarrow\HH(E)^{\oplus(m+1)}
 \longrightarrow\HH(T)\longrightarrow\HH(R_*)[1],
\]
since cyclic strings stay in one layer and $UV\simeq T$. Hence
$\HH_i(R_*)\simeq\HH_{i+1}(T)$ for $i\ge1$.

The finite-dimensional dg algebra $R_*$ has no positive cohomology.
The only possible positive entry from $Z_i$ to $Z_j$ is of degree
one from $P_i[1]$ to $P_0$. Its space $\mathcal L(0,i)^0=E^0$ is
hit by the differential from the $P_0$ endomorphisms, since
composition with $h_{0i}^*$ inserts the empty word.
Before taking opposites, matrices on $P_0^{\oplus m}\oplus\bigoplus_i P_i[1]$
are block upper triangular as $(P_0,P_j)=0$ for $j>0$. Projection onto
the two diagonal blocks has square-zero kernel on cohomology, since
one can subtract boundaries to make both diagonal entries zero.
For a degree-zero cycle with blocks $a,b$ the equation
$a_{ji}h_{0i}^*=h_{0j}^*b_{ji}$ holds in cohomology, with shifts
suppressed. Killing the generators retracts the inclusion of $E$
since their differentials have no constant terms. All degree-zero
terms lie in $E^0$, so the displayed equation identifies the classes
of $a_{ji},b_{ji}$ in $H^0E$ and both vanish for $i<j$ since then
$\mathcal L(j,i)=0$.
Thus both matrices are upper triangular on cohomology. Their common
diagonal gives a surjection $H^0 R_*\to(H^0 E)^{\times m}$ by simultaneous
right multiplication on each cone. Its kernel is nilpotent by strict
triangularity and the square-zero kernel above. Directedness gives
$H^0 C$ a nilpotent off-diagonal ideal with quotient $k^{24}$.
Together with $\rad H$ this proves that $H^0 E$, hence $H^0 R_*$,
is split basic.

\subsection*{Universal extensions}
We use the argument of \cite[Proposition~2.7, Step~2]{Eno}.
Take the nonpositive truncation $B$ of $R_*$, keeping cycles in
degree zero. If its lowest nonzero cohomology degree is $-d<0$, adjoin to
the object $u$ with endomorphisms $B$ an object $w$ with
$(w,w)=k$, $(u,w)=0$ and $(w,u)=(D_k B)[d-1]$ with the natural left
action. Choose cycles representing a basis $(\epsilon_i)_{i=1}^r$
of $\Hom^1(w,u)=D_kH^{-d}B$. Form the triangle
\[
 u\xrightarrow{\iota}Y\xrightarrow{\pi}w^{\oplus r}
 \xrightarrow{(\epsilon_i)}u[1].
\]
Applying $(u,-)$ and $(-,w)$ gives $(u,Y)\simeq B$ and
$(Y,w)\simeq k^r$. The complex $(w,u)$ has cohomology in $[1-d,1]$.
By the choice of the basis, the connecting map
$\Hom^0(w,w^{\oplus r})\to\Hom^1(w,u)$ is an isomorphism.
Hence $\iota$ induces isomorphisms $\Hom^j(w,u)\to\Hom^j(w,Y)$
for $j\le0$, and $(w,Y)$ has cohomology in $[1-d,0]$.
Applying $(-,Y)$ places the cohomology of $(Y,Y)$ in $[-d,0]$,
with bottom group the kernel of
\[
 H^{-d}B\longrightarrow\Hom^{1-d}(w,Y)^{\oplus r},
 \qquad v\longmapsto(\pm\iota v\epsilon_i)_i .
\]
Via $\iota$ the $i$th component evaluated at $1_B$ is
$\pm\epsilon_i(v)$, so the kernel is zero even for $d=1$.

Consequently $B'=\End(Y\oplus w)$ has cohomology in $[1-d,0]$.
For $f\in\Hom^0(Y,Y)$ write $f\iota=\iota a$ with $a\in H^0B$.
This determines $a$ uniquely and every $a$ occurs since $\Hom^1(w,Y)=0$.
The kernel of $f\mapsto a$ consists of maps through $\pi$ by exactness.
Maps $w\to Y$ and $Y\to w$
in degree zero factor through $\iota$ and $\pi$, respectively.
Thus $f\mapsto a$ together with the $w$-entry gives a surjection
$H^0B'\to H^0B\times k$. In the kernel the $Y$-entry factors first
through $\pi$ and then through $\iota$, and the $w$-entry vanishes.
Every product of three kernel elements therefore vanishes by $\pi\iota=0$.
This preserves split basicness.
The objects $Y,w$ generate the same perfect category as $u,w$,
so $\HH(B')\simeq\HH(B)\oplus k$ by triangularity and invariance
under opposites. Truncate and
repeat. Each step uses finite cones and shortens the interval.
Projection of the last truncation to degree-zero cohomology gives a quasi-isomorphism
to a finite-dimensional split basic ordinary algebra $A$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:free} and the trace triangle give
$\HH_1(A)\simeq k$ and $\HH_i(A)=0$ for $i>1$. Let $t$ count the extensions
and $b=\dim_k\HH_0(E)=24[15(15+|\mathsf P|)]^2$ for the poset $\mathsf P$ in Lemma~\ref{lem:poset}.
Since $\HH_{-1}(R_*)=\HH_{-1}(A)=0$, the triangle gives
\[
 0\longrightarrow k\longrightarrow\HH_0(R_*)\longrightarrow
 k^{(m+1)b}\longrightarrow k^b\longrightarrow0 .
\]
Thus $a=\dim_k\HH_0(A)=mb+1+t$. Embed $k=\Q(p)$ in $\C$ by choosing
any transcendental image of $p$. Extending a projective bimodule
resolution commutes with its trace, so the dimensions persist.
Again denote the resulting algebra by $A$.

For $A_n=A^{\otimes_{\C} n}$ the exterior tensor power of this
resolution is a projective bimodule resolution over $A_n$, exact in
positive degrees by K\"unneth. Tracing gives the tensor power of the
trace complex. Exactly $i$ factors must contribute degree one, giving
\[
 \dim_{\C}\HH_i(A_n)=
 \begin{cases}\binom ni a^{n-i}&0\le i\le n,\\0&i>n.\end{cases}
\]
The extended radical and then the sum of radical ideals in the tensor
factors are nilpotent with split semisimple quotients, so $A_n$ is basic.
Lift its coordinate idempotents orthogonally. Indeed replacing a lift
$v$ by $3v^2-2v^3$ squares the ideal containing $v^2-v$. Once $v$ is
idempotent continue in $(1-v)A_n(1-v)$, taking the last complement
as the last idempotent. Choose arrows lifting bases of the corners of
$\rad A_n/(\rad A_n)^2$. Together with the idempotents they generate by
induction on the radical powers. Independence modulo the first two
powers and nilpotence give an admissible ideal of relations.

The vertex counts for $H,C$ give $H^0E$ split semisimple quotient
$k^b$, and $H^0R_*$ has $m$ copies of this quotient. As each
extension adds one vertex, $A$ has $mb+t$ simple modules up to
isomorphism. Thus $A_n$ has $(a-1)^n$
simple modules, whereas $\dim\HH_0(A_n)=a^n$.

To see why these dimensions rule out finite global dimension, let $B$
be a finite-dimensional split basic algebra of finite global dimension.
On finite projectives use the matrix trace modulo $[B,B]$, extending
by zero on a projective complement in a finite free module.
The identity $\operatorname{tr}(uv)=\operatorname{tr}(vu)$ for rectangular
matrices modulo commutators proves independence of the complement
by using the inclusions and projections for the two choices.
For an endomorphism of a finite-dimensional left module take the alternating trace
of a lift to a finite projective resolution. A lift exists by lifting
successively along the surjections onto cycles. The same induction
applied to a difference gives uniqueness up to homotopy. Homotopies contribute zero by the same
identity. Comparison maps between resolutions, inverse up to homotopy,
therefore give equal traces. For $x\in\rad B$ filter the regular left
module by $Bx^j$. On each image right multiplication by $x$
factors through the inclusion of the next image. The traces of the
two orders of this factorization agree by applying cyclicity degree by
degree to lifts between the two resolutions. Iterating to the zero
image gives $[x]=0$ in $B/[B,B]$. Since $B/\rad B$ is commutative, $[B,B]\subseteq\rad B$
as well. Hence $\HH_0(B)=B/\rad B$ as vector spaces. Applying this to $A_n$ would give $a^n=(a-1)^n$.
Thus $\gld A_n=\infty$.
\end{proof}

\end{document}